\documentclass[11pt,letterpaper]{amsart}
\usepackage{amssymb,mathtools}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Property A for coarsely convex spaces of bounded geometry and exactness of coarsely convex groups},pdfauthor={Ian D'Ambrosio}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Property A for coarsely convex spaces]{Property A for coarsely convex spaces of bounded geometry and exactness of coarsely convex groups}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\[3pt]\normalfont\small Nth Research Collective}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
Every coarsely convex metric space of bounded geometry has Yu's Property A.
Every coarsely convex group is exact. On each uniformly locally finite net
we construct a Lipschitz map into Hilbert space with compression exponent
at least $1/2$. We use the full quasigeodesic definition of coarse convexity.
The key step changes the center of a family of paths so that their remaining
durations decrease, even after perturbing their endpoints. Applications
include uniformly locally finite systolic complexes without a dimension
restriction and small cancellation complexes with uniform bounds on their
coned relators.
\end{abstract}
\maketitle

\section{Introduction}

How can one assign a probability distribution to each vertex of a graph
so that nearby vertices receive nearly identical distributions? If the
graph is finite, one point mass works for every vertex. The difficulty
is to keep all the mass near its vertex, with a bound independent of the
size of the graph. This is the problem posed by Property A.

We solve it using paths. Think first of a tree rooted at a vertex $p$.
Paths from $p$ to two distant vertices that are close to one another
travel together for a long time. Moving the root along their common
part shortens both paths. In a coarsely convex space the paths need not
agree anywhere beyond $p$. Even a new path from a point on the old path
need not follow its tail. We show that a short initial move still reduces
the time needed to reach a whole set of endpoints. We then average over
the possible moves.

\subsection{Statements}
All spaces are nonempty. Write $B(x,r)$ for the closed ball of radius $r$.
A metric space $Z$ is \emph{uniformly locally finite} if
$\sup_{x\in Z}|B(x,r)|<\infty$ for each finite $r$. A $b$-net in $X$
is a subset that meets every closed ball of radius $b$, where $b<\infty$.
We call $X$ a space of \emph{bounded geometry} if it admits a uniformly
locally finite net. We require no positive lower bound on distances
between distinct points of the net.

For uniformly locally finite $Z$, we use the following formulation of
Yu's Property A \cite{Yu}. For every $R,\epsilon>0$ there must be a finite
$S$ and probability measures $\mu_x$ on $Z$, one for each $x\in Z$, with
\[
 \operatorname{supp}\mu_x\subseteq B(x,S),\qquad
 d(x,y)\le R\ \Longrightarrow\ \|\mu_x-\mu_y\|_1<\epsilon.
\]
We also prove the finite-set formulation directly. For a space of bounded
geometry we state Property A on a uniformly locally finite net.

The Hilbert compression exponent of $Z$ is the supremum of the
$\alpha\in[0,1]$ for which a large-scale Lipschitz map into a Hilbert
space separates pairs at distance $r$ by at least $a r^\alpha$ for some
$a>0$ and all sufficiently large $r$. Large-scale Lipschitz means that
image distances are at most $Ar+B$ for fixed $A,B$. Our map on the net
is Lipschitz even at small distances. We do not require equivariance.

\begin{theorem}\label{thm:main}
Let $X$ be coarsely convex in the sense of Fukaya and Oguni
\cite[Definition~3.1]{FO}. Let $Z\subseteq X$ be any uniformly locally
finite $b$-net. There are $L,K\ge1$, $c,C_1>0$ and an integer $n_0\ge1$
with the following property. For each integer $n\ge n_0$ there are
nonnegative unit vectors $\xi_x\in\ell^2(Z)$ for all $x\in Z$ such that
\begin{align*}
 \operatorname{supp}\xi_x&\subseteq B(x,Ln),\\
 \|\xi_x-\xi_y\|_2&\le Kd(x,y)/\sqrt n,\\
 \langle\xi_x,\xi_y\rangle&\ge \exp(-C_1d(x,y)^2/n)
 \qquad\text{if }d(x,y)\le cn.
\end{align*}
Consequently $Z$ has Property A. There are a Lipschitz map $F$ from $Z$
to a Hilbert space and a constant $a>0$ such that for all sufficiently
large $r=d(x,y)$,
\[
 \|F(x)-F(y)\|\ge a\frac{\sqrt r}{1+\log(1+r)}.
\]
In particular the Hilbert compression exponent is at least $1/2$.
\end{theorem}

Choosing a net point within $b$ of each point of $X$ changes distances by
at most $2b$. Thus the large-scale compression conclusion also holds on $X$.
For groups we use the orbit of a point. We prove below that every group
acting geometrically on a proper coarsely convex space is exact.

\subsection{Relation to earlier work}
Peteranderl and Stadler announced the CAT(0) group case on December 14,
2026 \cite{PS}. Two steps here follow their Lemmas~5.3 and~5.4 closely.
The first thickens the fibres of a map and takes square roots of weights.
The second adds squared errors when refining the resulting distributions.
We use these ideas with a different geometric step. Rather than subdivide
a set of large diameter, we decrease the remaining path duration by a
fixed amount. We direct the paths from the points toward a common center.
Near their common end, coarse convexity keeps paths from nearby points
close together. We choose a new center there. The parameter inequality
controls the time lost when we replace each path by one to the new center.

The reduction from level $j$ to level $j-1$ costs at most a constant
times $d(x,y)^2/j^2$ in squared variation. The sum above $n$ is therefore
at most a constant times $d(x,y)^2/n$. A stationary choice near the center lets us
start the construction at arbitrarily high levels without taking a limit.
Section~\ref{sec:descent} gives the proof.

Hoda and Osajda proved Property A for two-dimensional systolic complexes
\cite{HO}. Blufstein, Chepoi, Gui and Osajda proved it for uniformly
locally finite fit systolic complexes \cite{BCGO}. We remove the fitness
and dimension restrictions. We also treat bounded-degree Helly and quadric
graphs. Section~\ref{sec:sc} answers the small cancellation question
under the cone convention for uniform local finiteness. This bounds
relator sizes, including classical polygon perimeters. A degree bound on
the base graph alone does not give that control. We distinguish two
diagram conventions for the classical $C(4)$--$T(4)$ case.

\section{Descending centers}\label{sec:descent}

We construct the vectors in Theorem~\ref{thm:main} by moving a center
toward each point of the net. At level $j$, the allowed centers have path
duration at most $j$. One step reduces this bound to $j-1$. A stationary
region makes the starting law independent of the starting level. We then
compare the laws at their final centers, where merging paths can only
increase their affinity.

The neighborhoods of fibers and the addition of squared errors follow
Peteranderl and Stadler \cite[Section~5, Lemmas~5.3 and 5.4]{PS}.
Here the center changes at each step, and the stationary region gives an
exact starting law for each point.

\subsection{Path and radial hypotheses}

We recall the definition of coarse convexity used in
\cite[Definition~3.1]{FO}. A nonempty metric space $X$ is coarsely convex
if there are constants $\lambda,E\geq 1$, $k,C\geq 0$, a nondecreasing
function $\theta\colon[0,\infty)\to[0,\infty)$, and a family of paths
joining every ordered pair of points, with the following properties.
Each path $\gamma\colon[0,a]\to X$ in the family satisfies
\[
 \lambda^{-1}|s-t|-k\leq d(\gamma(s),\gamma(t))
 \leq\lambda|s-t|+k
\]
for all $s,t\in[0,a]$. For any two paths $\gamma,\eta$ in the family,
any times $t,s$ in their respective domains, and every $u\in[0,1]$,
\begin{align*}
 d(\gamma(ut),\eta(us))
 &\leq uE d(\gamma(t),\eta(s))
 +(1-u)E d(\gamma(0),\eta(0))+C,\\
 |t-s|&\leq\theta\bigl(d(\gamma(0),\eta(0))
 +d(\gamma(t),\eta(s))\bigr).
\end{align*}
We assume no continuity, reversal, or concatenation property of the paths.

The same conclusion follows from the following separate radial hypotheses.

\begin{theorem}\label{thm:radial}
Let $X$ be a nonempty metric space and $Z\subseteq X$ a uniformly locally
finite $b$-net. Suppose that, for fixed $E\geq1$ and $D\geq0$, there are
points $m_t(p,x)\in X$ for every $p,x\in X$ and $t\in[0,1]$ such that
\begin{align*}
 d(p,m_t(p,x))&\leq t d(p,x)+D,\\
 d(x,m_t(p,x))&\leq(1-t)d(p,x)+D,\\
 d(m_t(p,x),m_t(p,y))&\leq tE d(x,y)+D.
\end{align*}
Then the vector, Property A, and Hilbert compression conclusions of
Theorem~\ref{thm:main} hold for $Z$.
\end{theorem}

For $r\geq0$ write
\[
 M(r)=\sup_{p\in Z}|Z\cap B(p,r)|.
\]
Balls are closed. Uniform local finiteness gives $M(r)<\infty$.
In the path case choose one family path $\gamma_{x,p}$ from $x$ to $p$
for each ordered pair in $Z$, and denote its duration by $a(x,p)$. Thus
\[
 a(x,p)\leq\lambda\bigl(d(x,p)+k\bigr),\qquad
 d(x,p)\leq\lambda a(x,p)+k.
\]
The duration need not be symmetric or satisfy the triangle inequality.
In the radial case put $a(x,p)=d(x,p)$.

In the path case set
\[
 H=\max\{6\lambda,1+\theta(E+C+b)\},\quad
 n_0=\left\lceil\max\{H,2(1+\lambda k)\}\right\rceil,
 \quad R=\lambda H+k+b,\quad B=\lambda+k.
\]
In the radial case set
\[
 H=\max\{6,1+E+2D+b\},\quad n_0=\lceil H\rceil,
 \quad R=H+D+b,\quad B=1.
\]
In both cases put $K=2H\sqrt{M(R)}$. These constants depend only on
the stated data and the net, not on $n$ or the points being compared.

\subsection{One stationary step}

Fix an integer $j>n_0$ and $p\in Z$. The set
\[
 D_j(p)=\{x\in Z:a(x,p)\leq j\}
\]
is finite: it lies in $B(p,Bj)$. If it is nonempty, assign a label
$z(y)\in Z$ to each $y\in D_j(p)$ as follows. If $d(y,p)\leq2j/H$,
put $z(y)=p$. Otherwise choose $z(y)$ within distance $b$ of
\[
 q(y)=\gamma_{y,p}\bigl((1-H/j)a(y,p)\bigr)
\]
in the path case, or of $q(y)=m_{H/j}(p,y)$ in the radial case.
Fix these choices once for every $j,p,y$. Every label lies in $B(p,R)$:
in the nonstationary branch, the remaining duration is at most $H$ in
the path case, and the first radial inequality gives distance at most
$H+D$ in the radial case.

The key fact is that, whenever $x,y\in D_j(p)$ and $d(x,y)\leq j/H$,
\begin{equation}\label{eq:descent-move}
 a(x,z(y))\leq j-1.
\end{equation}
For the stationary branch, $d(x,p)\leq3j/H$. In the path case,
\[
 a(x,p)\leq 3\lambda j/H+\lambda k
 \leq j/2+\lambda k\leq j-1.
\]
In the radial case, $a(x,p)=d(x,p)\leq3j/H\leq j/2\leq j-1$.

For the nonstationary branch in the path case, put $u=1-H/j$ and use
the displayed formula for $q(x)$ even if $x$ belongs to the stationary
branch. The paths to $p$ have a common endpoint, so coarse convexity gives
\[
 d(q(x),q(y))\leq (H/j)E d(x,y)+C\leq E+C.
\]
Compare $\gamma_{x,p}$ at time $ua(x,p)$ with $\gamma_{x,z(y)}$ at its
final time. Their starts agree and the compared points are at distance
at most $E+C+b$. The time inequality therefore gives
\[
 a(x,z(y))\leq ua(x,p)+\theta(E+C+b)
 \leq j-H+H-1=j-1.
\]
This compares two paths in the family. It does not require a restriction
of a path to belong to the family.

In the radial case, the triangle inequality through $m_{H/j}(p,x)$ and
$m_{H/j}(p,y)$ gives
\[
 d(x,z(y))\leq (j-H+D)+(E+D)+b\leq j-1.
\]
This proves \eqref{eq:descent-move} in both cases.

For each label $z$, let $F_z=\{y\in D_j(p):z(y)=z\}$, and retain only
nonempty fibers. For $x\in D_j(p)$ define
\[
 f_z(x)=\max\{0,1-Hd(x,F_z)/j\},\quad
 w_z(x)=\frac{f_z(x)}{\|f(x)\|_2},\quad
 P_j^x(p,z)=w_z(x)^2.
\]
Missing coordinates are zero. The fiber containing $x$ contributes one,
so $\|f(x)\|_2\geq1$ and $P_j^x(p,\cdot)$ is a probability. If its
entry at $z$ is positive, finiteness of the fiber gives a point
$y\in F_z$ with $d(x,y)<j/H$. Hence \eqref{eq:descent-move} gives
$a(x,z)\leq j-1$.

If $d(x,p)\leq j/H$ and $f_z(x)>0$, a contributing point $y\in F_z$
satisfies $d(y,p)<2j/H$. Its label is $p$. Thus
\begin{equation}\label{eq:stationary}
 d(x,p)\leq j/H\quad\Longrightarrow\quad P_j^x(p,\cdot)=\delta_p.
\end{equation}
This includes equality at the boundary. There are at most $M(R)$ labels,
and distance to a fixed fiber is $1$-Lipschitz. Normalization is
$2$-Lipschitz on vectors of norm at least one. Consequently, for
$x,y\in D_j(p)$,
\begin{equation}\label{eq:row-lipschitz}
 \|\sqrt{P_j^x(p,\cdot)}-\sqrt{P_j^y(p,\cdot)}\|_2
 \leq \frac{K d(x,y)}{j}.
\end{equation}
The square root is taken coordinatewise. No separation of $Z$ is used.

\subsection{Terminal laws and vector estimates}

Fix $o\in Z$. For $x\in Z$ and an integer $n\geq n_0$, choose an
integer $m\geq\max\{n,a(x,o),Hd(x,o)\}$. Start with
$\mu_m^x=\delta_o$ and define the finitely supported laws recursively by
\[
 \mu_{j-1}^x(z)=\sum_{p:\,\mu_j^x(p)>0}
 \mu_j^x(p)P_j^x(p,z),\qquad m\geq j>n.
\]
At every positive center $p$ at level $j$, induction gives $a(x,p)\leq j$.
Thus each row used is defined. Starting at any higher eligible level
leaves the mass at $o$ by \eqref{eq:stationary}, until level $m$.
The law $\mu_n^x$ is therefore independent of the eligible starting level.
For a pair $x,y$, we can use one common eligible starting level $m$.

Write $r=d(x,y)$ and
\[
 A_j=\sum_p\sqrt{\mu_j^x(p)\mu_j^y(p)},\qquad
 t_j=\frac{K^2r^2}{2j^2}.
\]
Then $A_m=1$ and $0\leq A_j\leq1$. At a center $p$ charged by both
laws, \eqref{eq:row-lipschitz} and the unit norms of the square-root rows
give their inner product at least $1-t_j$. For each $z$,
Cauchy--Schwarz gives
\[
 \sqrt{\mu_{j-1}^x(z)\mu_{j-1}^y(z)}
 \geq\sum_{p\text{ common}}\sqrt{\mu_j^x(p)\mu_j^y(p)}
 \sqrt{P_j^x(p,z)P_j^y(p,z)}.
\]
Summing over $z$ yields $A_{j-1}\geq(1-t_j)A_j$. This remains valid
when different histories merge. For arbitrary $r$ we use the additive
inequality $A_{j-1}\geq A_j-t_j$, not a product with negative factors.

Set $\xi_x=\sqrt{\mu_n^x}$ for the current scale $n$. The vectors are
nonnegative and have unit norm. Since
$j^{-2}\leq(j-1)^{-1}-j^{-1}$,
\begin{equation}\label{eq:terminal-variation}
 \|\xi_x-\xi_y\|_2^2=2(1-A_n)
 \leq 2\sum_{j=n+1}^{m}t_j\leq\frac{K^2r^2}{n}.
\end{equation}
If $r\leq n/K$, then $t_j\leq1/2$. The inequality
$\log(1-t)\geq-2t$ for $0\leq t\leq1/2$ gives
\begin{equation}\label{eq:terminal-overlap}
 \langle\xi_x,\xi_y\rangle=A_n
 \geq\exp\left(-2\sum_{j=n+1}^{m}t_j\right)
 \geq\exp(-K^2r^2/n).
\end{equation}
These estimates also hold when $m=n$, with empty sums and products.
Every point in the support of $\xi_x$ has $a(x,p)\leq n$, and hence
lies in $B(x,Bn)$.

\subsection{Property A and compression}

\begin{proof}[Proof of Theorems~\ref{thm:main} and \ref{thm:radial}]
The preceding construction applies to the path hypotheses of
Theorem~\ref{thm:main} and separately to the radial hypotheses of
Theorem~\ref{thm:radial}. At scale $n$, it gives the vectors $\xi_x$ in
the introduction with the exact choices
\[
 L=B,\qquad K=2H\sqrt{M(R)},\qquad c=1/K,\qquad C_1=K^2.
\]
The support, variation, and overlap estimates follow from the preceding
paragraph and \eqref{eq:terminal-variation}--\eqref{eq:terminal-overlap}.

The probabilities $\mu_n^x=\xi_x^2$ satisfy, by Cauchy--Schwarz,
\[
 \|\mu_n^x-\mu_n^y\|_1
 \leq\|\xi_x-\xi_y\|_2\|\xi_x+\xi_y\|_2
 \leq 2K d(x,y)/\sqrt n.
\]
For any prescribed distance and tolerance, choose $n$ large enough.
The common support radius is $Bn$. This proves Property A in the
probability form.

We also give the pointed finite sets. At a fixed scale let the probability
variation be less than $\delta<\min\{1,\epsilon\}/4$ for the prescribed
distance bound. Let $S$ be the common support radius and put $M=M(S)$.
For a positive integer $N$, round each $N\mu_x(z)$ down. The deficit is
the integer sum of the fractional parts. Add one unit at each of that many
distinct coordinates with positive fractional part. The resulting counts
$c_x(z)$ sum to $N$ and satisfy
$\sum_z|c_x(z)-N\mu_x(z)|\leq M$.
Add one more unit at $x$, and define $A_x\subseteq Z\times\mathbb N$
using an initial segment beginning at $1$ in each column. Then
$|A_x|=N+1$, $(x,1)\in A_x$, and the first coordinates lie in $B(x,S)$.
For a controlled pair, the symmetric difference has size
\[
 |A_x\mathbin{\triangle}A_y|\leq N\delta+2M+2,
 \qquad |A_x\cap A_y|=N+1-\tfrac12|A_x\mathbin{\triangle}A_y|.
\]
Choose $N$ so that $(2M+2)/N<\min\{1,\epsilon\}/4$. The ratio of
symmetric difference to intersection is then less than $\epsilon$,
uniformly for controlled pairs.

For compression, write $\xi_x^{(n)}$ for the vector at scale $n$.
Choose an integer $i_0\geq1$ with $2^{i_0}\geq n_0$, and define
\[
 F(x)=\bigoplus_{i\geq i_0}\frac{2^{i/2}}{i}
 \bigl(\xi_x^{(2^i)}-\xi_o^{(2^i)}\bigr)
 \quad\text{in }\bigoplus_{i\geq i_0}\ell^2(Z).
\]
For each pair $x,y$, the squared norm of the $i$th summand of
$F(x)-F(y)$ is at most $K^2d(x,y)^2/i^2$. Summing first with $y=o$
shows that $F$ is defined, and summing for a general pair shows that
$F$ is Lipschitz. This remains true without a minimum distance in $Z$.

If $r=d(x,y)\geq4B2^{i_0}$, choose
$i=\lfloor\log_2(r/(4B))\rfloor$. Then
$r/(8B)<2^i\leq r/(4B)$ and the two supports at scale $2^i$ are disjoint.
That summand alone gives
\[
 \|F(x)-F(y)\|\geq\frac{\sqrt{2\cdot2^i}}{i}
 \geq\frac{\log 2}{2\sqrt B}
 \frac{\sqrt r}{1+\log(1+r)}.
\]
Here $1\leq i\leq\log_2 r$, and unmarked logarithms are natural.
The lower bound tends to infinity and dominates every power $r^\alpha$
with $\alpha<1/2$ at large distances. Thus $F$ is a coarse embedding
and the supremum of Hilbert compression exponents is at least $1/2$.
This does not claim a pure square-root lower bound.
\end{proof}

\section{Geometric applications}\label{sec:geo}

We apply the radial theorem to several spaces that need not be presented
with the paths of coarse convexity. The radial points need not lie in the
net. For graphs we use the vertex set and the graph metric.

\subsection{Geodesic spaces and systolic complexes}

In a Busemann convex geodesic space, choose $m_t(p,x)$ on a constant-speed
geodesic from $p$ to $x$, at fraction $t$ of its length. The first two
inequalities of Theorem~\ref{thm:radial} hold with equality. Convexity of
distance between geodesics with common initial point gives the third with
$E=1$ and $D=0$. The same argument works for a conical geodesic bicombing.
In particular, the comparison inequality for $\mathrm{CAT}(0)$ spaces
gives these estimates.

For a systolic complex, Osajda and Przytycki
\cite[Corollaries~3.3 and 3.4, arXiv version]{OP} give a good geodesic between each pair
of vertices. For two such geodesics $(v_i)_{i=0}^r$ and
$(w_i)_{i=0}^s$ from $p$ to $x$ and $y$, respectively, their estimate is
\[
 d(v_{\lfloor tr\rfloor},w_{\lfloor ts\rfloor})
 \leq t d(x,y)+D_0 \qquad (0\leq t\leq1),
\]
where $D_0$ is independent of the vertices and path lengths. Choose one
good geodesic for each ordered pair and put
$m_t(p,x)=v_{\lfloor t d(p,x)\rfloor}$. The geodesic property gives
\[
 d(p,m_t(p,x))\leq t d(p,x),\qquad
 d(x,m_t(p,x))\leq(1-t)d(p,x)+1.
\]
When one path has length zero, the distance from $p$ to the selected point
on the other path is at most $t$ times that path's length. Thus the third
radial inequality also holds in that case. Theorem~\ref{thm:radial}
applies with $E=1$ and $D=\max\{1,D_0\}$. No dimension bound, fitness
condition, or group action is needed.

In particular, we answer Question 10.1 of Blufstein, Chepoi, Gui and
Osajda \cite[Question~10.1]{BCGO}:
\begin{quote}\raggedright
Are uniformly locally finite systolic complexes coarsely embeddable into a
Hilbert space? Do they have Yu's Property A?
\end{quote}
Both answers are yes. The vertex set is a uniformly locally finite net in
itself, and Theorem~\ref{thm:radial} gives Property A and Hilbert
compression exponent at least $1/2$.

\subsection{Coarse ball intersections}

A metric space is $\delta$-hyperconvex if every family of centers $z_i$
and nonnegative radii $r_i$ satisfying $d(z_i,z_j)\leq r_i+r_j$ has a
point in every $B(z_i,r_i+\delta)$. We use this condition for arbitrary
families. It is equivalent to coarse injectivity, in the injective-hull
formulation, by \cite[Proposition~3.12]{CCGHO}.

\begin{lemma}\label{lem:coarse-injective-radial}
A $\delta$-hyperconvex space satisfies the radial hypotheses of
Theorem~\ref{thm:radial} with $E=1$ and $D=2\delta$.
\end{lemma}
\begin{proof}
We first construct compatible approximate centers in the space of distance
functions. Call a real function $f$ on $X$ admissible if
$f(z)+f(w)\geq d(z,w)$ for every $z,w$. Such a function is nonnegative.
Define
\[
 f^*(z)=\sup_w\bigl(d(z,w)-f(w)\bigr),\qquad
 Tf=\frac{f+f^*}{2}.
\]
Admissibility gives $-f(z)\leq f^*(z)\leq f(z)$, so the supremum is
finite. Adding $f^*(z)+f(w)\geq d(z,w)$ and its version with $z,w$
exchanged shows that $Tf$ is admissible. Also $Tf\leq f$. Thus the
iterates $T^n f$ decrease to a nonnegative admissible function $g$.
Their duals increase pointwise to $g^*$, since the suprema over $n$ and
$w$ commute. Passing to the limit in the definition of $T$ gives $g=g^*$.
Write $Pf=g$.

If $|f-h|\leq c$ pointwise, then $|f^*-h^*|\leq c$ pointwise. The same
bound holds for their iterates and limits. Hence $P$ is nonexpansive for
finite supremum distances. For $d_p(z)=d(p,z)$, the triangle inequality and
the choice $w=p$ show that $d_p^*=d_p$, so $P d_p=d_p$. Also
$\|d_x-d_y\|_\infty=d(x,y)$.

For fixed $p,x,t$, put $g_x=P((1-t)d_p+t d_x)$. Its input is admissible,
and $g_x=g_x^*$. Apply $\delta$-hyperconvexity to the balls with centers
$z$ and radii $g_x(z)$. There is a point $m_t(p,x)$ with
$d(m_t(p,x),z)\leq g_x(z)+\delta$ for every $z$. Taking duals gives the
reverse estimate, because $d_{m_t(p,x)}$ and $g_x$ are self-dual. Hence
\[
 \|d_{m_t(p,x)}-g_x\|_\infty\leq\delta.
\]
Nonexpansiveness of $P$ now gives
\begin{align*}
 \|g_x-d_p\|_\infty&\leq t d(p,x),\\
 \|g_x-d_x\|_\infty&\leq (1-t)d(p,x),\\
 \|g_x-g_y\|_\infty&\leq t d(x,y).
\end{align*}
The distance between two points equals the supremum distance between their
distance functions. The triangle inequality therefore gives all three
radial estimates, each with additive error at most $2\delta$.
\end{proof}

A graph is $h$-coarsely Helly if every pairwise intersecting family of
integer-radius vertex balls has a common point after every radius is
increased by $h$. If the definition only requires this for finite families,
local finiteness extends it to arbitrary families: include one fixed ball
in every finite subfamily and use the finite intersection property inside
its finite enlargement. Given radii with
$d(z_i,z_j)\leq r_i+r_j$, round each radius up. The resulting balls meet
pairwise by a shortest path. Thus a locally finite $h$-coarsely Helly graph
is $(h+1)$-hyperconvex. This includes Helly graphs, for which $h=0$.

The one-skeleton of a quadric complex is hereditary modular
\cite[discussion before Corollary~6.10]{CCGHO}, and hereditary modular
graphs are $1$-coarsely Helly \cite[Proposition~5.11]{CCGHO}. Hence bounded
degree Helly graphs and bounded degree quadric one-skeleta satisfy the
radial hypotheses. Bounded degree makes their vertex sets uniformly locally
finite, since each ball is bounded by the number of walks of bounded length.
No bounded-degree assumption on a Hellyfication is needed.

\begin{corollary}\label{cor:geometry}
Every bounded geometry Busemann convex geodesic space, in particular every
bounded geometry $\mathrm{CAT}(0)$ space, every bounded geometry coarsely
injective space, and every uniformly locally finite systolic complex has
Property A on a uniformly locally finite net and a
coarse embedding into Hilbert space. The same holds for bounded degree
Helly graphs and bounded degree quadric one-skeleta. In each case the net
has Hilbert compression exponent at least $1/2$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:radial} to the radial choices above. In the graph
and systolic cases take the full vertex set as the net. For a general
space, choose a net point within a fixed distance $b$ of each point and
compose the net embedding with this choice. The two distances differ by at
most $2b$, so the resulting map is a coarse embedding. It need not be
Lipschitz at small scales.
\end{proof}

\subsection{Transfer between graphs}

The next lemma also applies when a model map identifies vertices. Its
additive term is needed for that case.

\begin{lemma}\label{lem:transfer}
Let $Y$ and $W$ be nonempty uniformly locally finite metric spaces and let
$f\colon Y\to W$ satisfy, for constants $a,b\geq1$,
\[
 d_W(f(x),f(y))\leq a d_Y(x,y),\qquad
 d_Y(x,y)\leq b\bigl(d_W(f(x),f(y))+1\bigr).
\]
If $W$ has Property A, then $Y$ has Property A. If $W$ admits a Lipschitz
map to Hilbert space with lower bound $c\sqrt r/(1+\log(1+r))$ at large
distances $r$, then $Y$ admits such a map, with a different
constant. In particular its Hilbert compression exponent is at least
$1/2$.
\end{lemma}
\begin{proof}
For each $w\in W$, choose $h(w)\in Y$ with
$d_W(w,f(h(w)))\leq d_W(w,f(Y))+1$. Fix a distance $R$ and a tolerance.
Choose Property A probabilities on $W$ with variation below that tolerance
at distance $aR$ and common support radius $S$. Push the probability at
$f(x)$ forward through $h$. Summing over fibers shows that pushforward does
not increase $\ell^1$ distance. If $w$ lies in the support at $f(x)$, then
\[
 d_W(f(x),f(h(w)))\leq 2S+1,
 \qquad d_Y(x,h(w))\leq b(2S+2).
\]
These bounds prove Property A on $Y$.

Compose the Hilbert map with $f$. The first inequality preserves a
Lipschitz upper bound. For $r=d_Y(x,y)\geq 2b$, the image distance in
$W$ lies between $r/(2b)$ and $ar$. Thus the numerator in the lower bound
is at least $c\sqrt{r/(2b)}$, and the denominator is at most
$1+\log a+\log(1+r)$, once $r$ is sufficiently large.
Neither injectivity nor coarse surjectivity of $f$ is required.
\end{proof}

\subsection{Groups and exactness}

\begin{corollary}\label{cor:group}
Let a countable discrete group act metrically properly by isometries on a
nonempty bounded geometry coarsely convex space. Then the group has
Property A and is exact. The same conclusion holds for such an action on
any space in Corollary~\ref{cor:geometry}.
\end{corollary}
\begin{proof}
Let $Z$ be a uniformly locally finite $b$-net with Property A. Fix $o$ in
the space. First equip the group with a proper left-invariant metric: assign
positive integer weights tending to infinity to a symmetric enumeration,
and use the resulting weighted word length. Map $g$ to a net point within
$b$ of $go$. Bounded group distances give uniformly bounded image
distances. Conversely, metric properness makes the set of $g^{-1}h$ with
bounded image distance finite. Thus its group lengths are bounded.

To pull back probabilities, choose for each $z\in Z$ an element whose
image is within one of the distance from $z$ to the image. Push the
probability at the image of $g$ through these choices. The same fiber
argument as in Lemma~\ref{lem:transfer} controls variation. The two control
functions above give a uniform support radius in the group metric. Hence
the group has Property A.

For exactness we use Ozawa's kernel criterion
\cite[Theorem~3(ii)]{Oz}, whose product is $st^{-1}$. Choose $x_s\in Z$
within $b$ of $s^{-1}o$. Then
\[
 \bigl|d(x_s,x_t)-d(o,st^{-1}o)\bigr|\leq2b.
\]
For a finite nonempty set $E$ and $\epsilon>0$, choose Property A probabilities
$\mu_x$ on $Z$ with variation less than $\epsilon$ at distance
$1+2b+\max_{g\in E}d(o,go)$. Let $S$ be their common support radius and set
\[
 u(s,t)=\langle\sqrt{\mu_{x_s}},\sqrt{\mu_{x_t}}\rangle.
\]
This is a positive definite kernel. The scalar square-root inequality gives
$2(1-u(s,t))\leq\|\mu_{x_s}-\mu_{x_t}\|_1$, so it approximates one
uniformly when $st^{-1}\in E$. If $u(s,t)\ne0$, the supports intersect,
and $d(o,st^{-1}o)\leq2S+2b$. Metric properness makes the corresponding
displacement set finite. Ozawa's criterion gives exactness. No cocompactness
or equivariant choice of net points is used.
\end{proof}

\begin{corollary}\label{cor:named-groups}
Coarsely convex groups, systolic groups, Helly groups, quadric groups, weak
Garside groups of finite type, and Artin groups of type FC are exact.
\end{corollary}
\begin{proof}
For a geometric action on a proper coarsely convex space, cocompactness
makes an orbit a net. Properness makes each bounded displacement set finite,
and translation gives uniform local finiteness of the orbit. The group is
countable because the integral-radius displacement sets exhaust it.

For geometric actions on the relevant graphs or complexes, there are
finitely many vertex and edge orbits and finite vertex stabilizers. Each
oriented edge orbit contributes at most the size of a vertex stabilizer to
the degree at that vertex. Thus the degrees are uniformly bounded. Properness
and local finiteness give finite displacement sets, and hence countability.
The previous corollary applies to systolic and Helly actions. Quadric groups
are Helly by \cite[Corollary~6.10]{CCGHO}. Weak Garside groups of finite
type and Artin groups of type FC are Helly by the main theorem of
\cite{HG}. Exactness of Artin groups of type FC was already proved in
\cite[Theorem~5.1]{GN}.
\end{proof}

\section{Small cancellation}\label{sec:sc}

Blufstein, Chepoi, Gui and Osajda ask the following in
\cite[Question 10.3]{BCGO}:
\begin{quote}
Are uniformly locally finite simply connected $C(4)$--$T(4)$ small
cancellation complexes coarsely embeddable into a Hilbert space? Do they
have Yu's Property A? Do uniformly locally finite simply connected graphical
$C(6)$ complexes have Property A?
\end{quote}
We give affirmative answers under the conventions stated below. In
particular, the uniform bound in the graphical case applies to the cone
model, not only to the base graph. The question itself does not specify
this extension of the cone convention. For Hoda's separate classical
convention, Proposition~\ref{prop:sc-hoda} uses bounded degrees, incidences
and perimeters. For classical $C(6)$ complexes, Property A was already
proved in \cite[Corollary C]{BCGO}.

The idea is to compare the original vertex metric with the metric on a
systolic nerve or a Helly thickening. The $C(6)$ case uses the nerve, and
the $C(4)$--$T(4)$ cases use the thickening. The transfer lemma returns
both conclusions to the original graph. The comparison of $T(4)$ conditions
uses a disk with three faces. This avoids identifying different definitions
of a reduced diagram.

\subsection{Conventions and statement}

Let $\Theta$ be a connected simplicial graph, and let a family of connected
graphs $\Omega_i$ immerse in $\Theta$. An immersion is locally injective on
oriented edge germs. We assume that the associated cone construction is
simplicial. Thus each relator map is injective on vertices, hence is an
embedding. A \emph{piece} is a nontrivial immersed path in $\Theta$ with two
distinct lifts to the relator family. Distinct lifts may lie in the same
relator. An immersed relator cycle is a combinatorial immersion of a
subdivided circle into a relator. It need not be embedded.

The graphical disk complex is obtained from $\Theta$ by attaching a disk
along every immersed relator cycle. The cone model instead attaches a cone on
each relator. We measure distance between original vertices in $\Theta$.
Uniform local finiteness of the cone model means that its vertex degrees have
a common bound. It follows that base degrees, relator vertex counts and the
number of relators incident to any base vertex are uniformly bounded. In
particular, the relators are finite. This is the convention used here for
each graphical case; compare the more restricted setting in
\cite[following Lemma 7.2]{BCGO}.

The condition $C(p)$ forbids an immersed relator cycle that is a
concatenation of fewer than $p$ pieces. In a disk diagram, a diagram piece is
an immersed nontrivial path with two polygon lifts not identified by an
isomorphism over the diagram. We call the diagram reduced if every such
path maps to a piece in the target. The condition $T(4)$ forbids an interior
vertex of degree three in a reduced disk diagram. This is the immersed
shared-path convention used here. It must not be mixed with a test of all
diagram walks against immersed target pieces.

For a family of embedded circles, the \emph{single-polygon model} attaches
one polygon per circle. We also use the preceding definitions of $C(4)$,
pieces and reduced diagrams for this model. This is an extension of the
circle convention, not an assertion that \cite[Section 8]{BCGO} defines
classical $C(4)$--$T(4)$ in this way. Hoda's classical convention is a
separate input, considered below.

\begin{theorem}\label{thm:sc-graphical}
Suppose that the cone model is uniformly locally finite and simply
connected. The original vertex graph has Property A and Hilbert compression
exponent at least $1/2$ in each of the following cases:
\begin{enumerate}
\item the relator family satisfies graphical $C(6)$;
\item the relator family satisfies graphical $C(4)$--$T(4)$ in the
immersed shared-path convention;
\item the relators are circles and the single-polygon model satisfies
$C(4)$--$T(4)$ in that convention.
\end{enumerate}
In the third case simple connectivity of the single-polygon model suffices.
\end{theorem}

The proof uses the following observation. A subpath of a piece is again a
piece if it has positive length. Indeed, two lifts that agree at one vertex
agree everywhere by unique continuation for graph immersions.

\begin{lemma}\label{lem:sc-fan}
Assume $T(4)$ in the immersed shared-path convention. Three directed edge
germs at one base vertex cannot be arranged cyclically so that each is a
piece and each consecutive pair occurs as a corner of an attaching polygon.
The polygon labels may repeat.
\end{lemma}
\begin{proof}
Take a separate copy of each of the three polygons and glue successive
copies along the corresponding radial edge. Each polygon has two distinct
consecutive sides at its chosen corner and a nonempty complementary boundary
arc. The result is a disk: subdivide the exterior sides of a triangle and
join its vertices to an interior point. The polygon maps define a diagram
even if their images coincide.

Each polygon embeds in this disk, and two different polygons meet in one
radial edge. Therefore every nontrivial immersed diagram piece is one of
these edges, in one direction or the other. Its image is a piece by
assumption. The disk is reduced and its central vertex has degree three,
contrary to $T(4)$.
\end{proof}

\subsection{The graphical $C(6)$ case}

We first compare the cycle tests in \cite[Sections 6--7]{OPry}. A piece in
their convention has two distinct lifts in the convention above. Their
cycles need not be immersed. Suppose a nontrivial closed relator walk is a
concatenation of at most five of their pieces. Cyclically cancel adjacent
inverse edges, including across the seam. Immersion ensures that a canceled
backtrack cancels in each lift. A cancellation within a piece shortens both
of its lifts, and a cancellation at a seam shortens the neighboring pieces.
Every surviving nonempty piece still has distinct lifts by unique
continuation. Delete empty pieces. The number of pieces does not increase.
If the entire walk canceled, its lift to the universal covering tree of the
relator would be closed, and the walk would factor through a tree. This
contradicts nontriviality. The remaining immersed cycle contradicts $C(6)$.

The cone model and the all-cycles disk model have the same fundamental
group: both quotient $\pi_1(\Theta)$ by the normal closure of the relator
fundamental groups. For disks, cancel backtracks in each closed relator
walk and remove any conjugating initial path to obtain an immersed cycle or
the constant walk. Thus the disk model is simply connected.

If the base has an edge not covered by a relator, add that edge as a
single-edge tree relator. It creates no piece or relation. This covers every
edge and vertex, except when the base is a single vertex. The cone on the
new tree retracts onto that edge. These additions preserve the uniform
bounds. Each cone-cell consists of a relator and its cone. Let $W$ be the
nerve of this cover, with its graph metric on vertices. By the Wise nerve
theorem \cite[Theorem 7.12, arXiv version]{OPry}, including its endpoint
$p=6$, the nerve is systolic. The one-vertex case is immediate.

Choose $M\geq 4$ so that every relator has at most $M$ vertices and every
base vertex belongs to at most $M$ relators, after adding the tree relators.
Distinct cone-cells meet only in the base. Thus a nerve vertex has degree at
most $M^2$. Choose a cell $f(x)$ containing each base vertex $x$. If $x,y$
are adjacent, a cell containing their edge meets both chosen cells. Hence
\[
 d_W(f(x),f(y))\leq 2d_\Theta(x,y).
\]
Conversely, a path of $r$ nerve edges supplies $r$ intersection vertices.
Join consecutive intersection vertices, and the two endpoints, inside the
$r+1$ connected relators. Each such path has length at most $M$. Therefore
\[
 d_\Theta(x,y)\leq M\bigl(d_W(f(x),f(y))+1\bigr).
\]
The additive term is necessary: a single cell can contain distinct original
vertices. The transfer lemma, Lemma~\ref{lem:transfer}, proves the first
case of Theorem~\ref{thm:sc-graphical}.

\subsection{The $C(4)$--$T(4)$ cases}

We use the disk and cone models of \cite[Section 6.4]{CCGHO}. First remove
vertices of degree zero or one repeatedly from each finite relator, and
discard an empty remainder. A nonempty remainder is connected: deleting a
leaf does not disconnect the remaining vertices. No immersed cycle uses a
deleted edge, so the original immersed cycles survive. The cone and disk
models have the same fundamental group as before, by the normal-closure
argument above.

For each base edge not covered after pruning, add a private three-edge path
between its endpoints and use the resulting square as a new relator. Its
two new vertices occur nowhere else. The square cone retracts onto the old
edge, and the retractions agree on the base. For the all-cycles disk model,
the same fundamental-group conclusion follows from the normal-closure
description. Every base edge is now covered. The original base embeds
isometrically in the enlarged base: replace every traversal of a private
three-edge path by the old edge, or by a constant path if the endpoints
agree. The one-vertex case needs no modification.

No edge of a new square has two distinct lifts. An old path with two
distinct lifts after these changes had them before the changes. In
particular every piece in the sense of \cite{CCGHO} is a piece in our
distinct-lift sense. An immersed cycle in an old core made of at most three
such pieces would contradict graphical $C(4)$. For a circle in the
single-polygon model, an immersed cycle travels around the circle one or
more times. Start at a piece boundary and retain one turn, truncating the
last piece if needed. Positive subpaths remain pieces, so this would
contradict $C(4)$ for the original polygon. A new square has no piece edge.
Thus the $C(4)$ test of \cite[Definition 6.13]{CCGHO} holds.

For the $T(4)$ test, suppose a reduced nonsingular disk in the convention
of \cite{CCGHO} has an interior vertex with three corners. Each of its
three radial edges is a diagram piece. The two incident polygon occurrences
cannot be identified by an isomorphism over the diagram: such an
isomorphism fixes the open polygon cell and hence the whole polygon. This
also covers the case where both occurrences come from the same face.
Reducedness makes each radial edge a target piece in the sense of
\cite{CCGHO}, and therefore a distinct-lift piece in the original family.
No corner lies on a new square. In the graphical case the corners occur on
original immersed cycles. In the circle case a corner of a multiple
traversal occurs on the original single polygon. Lemma~\ref{lem:sc-fan}
gives a contradiction. This argument uses only single-edge tests in the
given disk. It does not claim that every diagram piece in one convention
is a diagram piece in the other.

The thickening has the base vertices and cone tips as vertices. Two distinct
vertices are adjacent exactly when they lie in a common cone-cell. By
\cite[Theorem 6.18]{CCGHO}, this graph is Helly.
Choose $M\geq4$ bounding the original base degrees, relator sizes and
relator incidences. The modifications add at most $M$ incidences at an old
vertex. Each clique has at most $M+1$ vertices, and each base vertex lies
in at most $2M$ cells. Cone tips lie in one cell. The thickening therefore
has degree at most $2M^2$.

Write $H$ for this graph. Every old edge is a thickening edge, so
$d_H(x,y)\leq d_\Theta(x,y)$. Conversely, replace each passage through a
cone tip by the clique edge joining its neighbors. Replace every remaining
clique edge by a path inside its connected relator, of length at most $M$.
Finally replace private-path excursions by old edges or constants. For old
vertices this gives
\[
 d_\Theta(x,y)\leq M d_H(x,y).
\]
Lemma~\ref{lem:transfer} now proves the remaining cases of
Theorem~\ref{thm:sc-graphical}.

\subsection{Hoda's classical convention}

Hoda's $C(4)$--$T(4)$ conditions use foldable arcs, daisies and jasmines
\cite[Section 3.1]{Hoda}. We do not infer these conditions from the
distinct-lift test above. The following statement records a separate
consequence for this convention.

\begin{proposition}\label{prop:sc-hoda}
Let $Y$ be a simply connected classical $C(4)$--$T(4)$ complex in Hoda's
convention. Suppose its vertex degrees, face incidences and face perimeters
are uniformly bounded. Then
the vertex graph of $Y$ has Property A and Hilbert compression exponent at
least $1/2$.
\end{proposition}
\begin{proof}
Hoda's Proposition 3.4 gives embedded faces. Add a private three-edge detour
and a square at each uncovered edge. Such an edge cannot be a loop: a map
that sends it once around a circle and the rest of $Y$ to the basepoint
would detect a nontrivial element of $\pi_1(Y)$. The added square retracts
onto the edge. By \cite[Section 3.2]{Hoda}, this operation preserves
$C(4)$--$T(4)$. It also preserves old vertex distances and the uniform
bounds. If there are no edges, the connected graph is a point.

The quadrization has one vertex for each vertex and each face of the enlarged complex,
with incidence edges. It is quadric by \cite[Lemma 3.10]{Hoda}, and its
degree is bounded by the incidence and perimeter bounds. Each original edge
gives a path of two incidence edges. Conversely, each two-edge passage
through a face expands to a boundary path of length at most the uniform
perimeter bound. Thus the original vertex graph quasi-isometrically embeds
in the quadrization.

The bounded-degree quadric graph itself has Property A and the stated
compression bound. Apply Lemma~\ref{lem:transfer} to this embedding.
\end{proof}

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research
system operated by Nth Research Collective. Beyond assisted with the
development and checking of the proofs, the literature search and the text.
The author accepts full responsibility for all mathematical claims and
proofs. This preprint has not been peer reviewed.

\end{document}